\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools,geometry,graphicx}
\usepackage{eso-pic,xcolor,tikz}
\usepackage[hidelinks,unicode,bookmarksnumbered]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\numberwithin{equation}{section}
\newtheoremstyle{research}{8pt plus 2pt}{7pt plus 2pt}{\itshape}{}{\bfseries}{.}{.5em}{}
\theoremstyle{research}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\PaperTitle}[2]{%
  \pdfbookmark[0]{#1}{title.en}\thispagestyle{plain}\vspace*{2mm}%
  \begin{center}{\fontsize{18}{22}\selectfont\bfseries #1\par}
  \vspace{10pt}{\large #2\par}\end{center}\vspace{3pt}}
\newenvironment{paperabstract}{\begin{list}{}{\leftmargin=5mm\rightmargin=5mm}\item[]\small
  \noindent\textbf{Abstract.}\enspace\ignorespaces}{\end{list}}
\newcommand{\PaperKeywords}[1]{\begin{list}{}{\leftmargin=5mm\rightmargin=5mm}\item[]\small
  {\itshape Keywords.}\enspace #1.\par
  {\itshape 2020 Mathematics Subject Classification.}\enspace 37B10, 37A30.\end{list}}
\hypersetup{pdftitle={Pure discrete spectrum for irreducible Pisot substitutions},pdfauthor={Chunqing Liu and Chuyu Liu},pdfsubject={Substitution dynamics and tiling flows},pdfkeywords={Pisot substitution, pure discrete spectrum, tiling flow},pdflang={en}}
\begin{document}
\PaperTitle{\texorpdfstring{Pure discrete spectrum\\for irreducible Pisot substitutions}{Pure discrete spectrum for irreducible Pisot substitutions}}{Chunqing Liu\qquad Chuyu Liu}
\begin{paperabstract}
We prove that the two-sided shift of an irreducible Pisot substitution has pure discrete spectrum, as does the tiling flow for every choice of positive Perron tile lengths. The proof compares two ways of measuring cancellation between substituted lattice paths. For an alphabet of size \(d\ge2\), a nonzero finite cycle and its first \(d-2\) images form a basis of the cycle space over a rational function field. A division estimate in a strip of bounded relative width then compares the growth of any two fixed cycles. Geometrically, a typical fibre of multiplicity greater than one in the ancestral phase factor would produce two cycles with incompatible growth. This proves almost-everywhere injectivity of the factor. The argument applies to unit and nonunit Pisot numbers alike.
\end{paperabstract}
\PaperKeywords{Pisot substitutions, pure discrete spectrum, tiling flows, lattice cycles}

\section{Introduction}\label{en:sec:intro}
Let \(\sigma\) be a nonerasing substitution on a finite alphabet \(\mathcal A\) of cardinality \(d\), so that each letter has a nonempty finite word as its image. Write \([w]\) for the column of letter counts in a finite word \(w\). The matrix \(M_{ij}=|\sigma(j)|_i\) satisfies \([\sigma(w)]=M[w]\). Its powers determine how many letters of each kind occur in a large substituted word. The spectrum of the shift depends on their order. The irreducible Pisot substitution conjecture asserts that a condition on this counting matrix determines the spectral type of the ordered system.

We call a substitution \emph{irreducible Pisot} if the characteristic polynomial of \(M\) is irreducible over \(\mathbb Q\), has a real root \(\beta>1\), and has all its other roots strictly inside the unit circle. A nontrivial block triangular form of \(M\) under permutation would factor its characteristic polynomial, so \(M\) is irreducible as a nonnegative matrix. Its period is the number of eigenvalues on its spectral circle, where \(\beta\) is the only eigenvalue, so \(M\) is primitive, meaning that some positive power has strictly positive entries~\cite[p.~699]{en:SS}. Thus \(\beta\) is the Perron eigenvalue and its minimal polynomial has degree \(d\). We write \(f\) for the positive right eigenvector normalized by \(\sum_i f_i=1\). Choose any positive left Perron eigenvector \(\ell\), use its coordinates \(\ell_i\) as tile lengths, and put \(L=\ell f\).

A word is legal if it occurs as a contiguous subword of some \(\sigma^n(a)\). Let \(X=X_\sigma\subset\mathcal A^{\mathbb Z}\) consist of the sequences all of whose finite subwords are legal, and let \(T\) be the left shift, given by $(Tx)(n)=x(n+1)$. The tiling flow with lengths \(\ell\) is the suspension
\[
 \Omega_\ell=(X\times\mathbb R)/{\sim},\qquad
 (x,s)\sim(Tx,s-\ell_{x(0)}),\qquad \tau_t[x,s]=[x,s+t],
\]
where the indicated identifications generate the equivalence relation. With the tiles indexed using the representative \((x,s)\), tile zero has type \(x(0)\) and left endpoint \(-s\).

\begin{theorem}\label{en:thm:main}
Let \(\sigma\) be an irreducible Pisot substitution on a finite nonempty alphabet. Then \(X_\sigma\) is nonempty. The shift \(T\) has a unique invariant Borel probability and has pure discrete spectrum for this probability. For every positive left Perron eigenvector \(\ell\), the same conclusions hold for the real flow \((\Omega_\ell,\tau)\).
\end{theorem}

Eigenfunctions are understood to be nonzero. For a measure-preserving transformation, pure discrete spectrum means that its eigenfunctions span a dense subspace of complex \(L^2\). For a flow we require common eigenfunctions of all the time maps. Thus each such function \(v\) has a frequency \(\omega\in\mathbb R\) with \(v\circ\tau_t=e^{\mathrm i\omega t}v\) in \(L^2\) for every \(t\). For the empty alphabet the characteristic polynomial is $1$, so the hypotheses have no instance. Theorem~\ref{en:thm:main} includes substitutions with \(|\det M|>1\).

\subsection{The two estimates}
Regard a word as a path in \(\mathbb Z^d\), each letter \(i\) giving a step \(e_i\). Two paths starting at the same vertex and with the same letter counts have the same endpoint. Their signed difference is a cycle. Substitution acts on finite edge chains by an operator \(S\). Before taking the size \(\|S^nC\|_1\), we collect equal edges with signs; in particular two long words may have a very small difference. For example, under \(a\mapsto ab,\ b\mapsto a\), the paths \(ba\) and \(ab\) bound a unit square. Their images \(aab\) and \(aba\) share their first edge. The remaining difference is the negative of the same square translated by \(e_a\). Every iterate of this cycle therefore has norm four.

For a general substitution the individual norms are harder to compute. It suffices to compare them. For any fixed cycles \(C\ne0\) and \(D\), Theorem~\ref{en:thm:compare} gives
\begin{equation}\label{en:eq:intro-compare}
                  \|S^nD\|_1\le K(C,D)\|S^nC\|_1\qquad(n\ge0).
\end{equation}
Translations of cycles act as Laurent monomials. Over the fraction field, a failure of the iterates of \(C\) to span the cycle space would yield a small invariant subspace. Its maximal minors, restricted to the curve \(X_i=\exp(\ell_i t)\), yield a rational number of the form \(\beta^k\theta_1\cdots\theta_r\), where \(1\le r\le d-2\) and the \(\theta_j\) are conjugates of \(\beta\). There is a conjugate missing from this expression. Sending it to \(\beta\) makes the modulus of the product strictly less than one, which is impossible for a nonzero rational algebraic integer. Passing from spanning to the norm estimate requires one further step: division by a fixed Laurent polynomial can be truncated uniformly within the range of heights occupied by the substituted chain.

On the geometric side we record a torus phase for a tiling and for each of its ancestors. Translation then acts by rotation on a compact abelian group. Suppose that a typical phase admits more than one history. At an exceptional phase, compare two tuples of histories obtained as limits of enumerations of complete typical fibres. The multiplicities of their labelled endpoints differ. Cutting at two places where the crossing tiles agree gives a fixed nonzero cycle whose \(n\)-th iterate has norm \(o(\beta^n)\). In a typical fibre, on the other hand, we can find overlapping tiles in two distinct histories whose descendants never agree in both position and label. They give another fixed cycle whose norm after \(n\) substitutions is at least a positive constant times \(\beta^n\). The two estimates contradict~\eqref{en:eq:intro-compare}. Thus a typical phase specifies a unique history. Group characters give the full spectrum of the history flow, and Section~\ref{en:sec:spectrum} passes the conclusion to the two systems of the main theorem.

\subsection{Related work}
Akiyama, Barge, Berthé, Lee and Siegel state the symbolic and tiling versions of the conjecture and explain their equivalence~\cite[Conjectures~4.1 and~4.2]{en:Survey}. For unique ergodicity of repetitive self-similar tilings of finite local complexity, see Solomyak~\cite{en:Sol}. In the two-letter case, Barge and Diamond proved strong coincidence~\cite{en:BD}, Hollander and Solomyak proved pure discrete spectrum for the symbolic system~\cite{en:HS}, and Sirvent and Solomyak established the tiling-flow result~\cite[Corollary~5.4]{en:SS}. Barge proved pure discrete spectrum for tiling flows of Pisot $\beta$-substitutions~\cite{en:Barge}. Known three-letter cases include finite compositions in which each of the three basic Arnoux--Rauzy substitutions occurs at least once~\cite[Theorem~1.1]{en:BJS}, as well as parameter families studied by Mercat and Akiyama~\cite{en:MA}.

Rauzy constructed a geometric model of a torus translation from the Tribonacci substitution~\cite{en:Rauzy}. Arnoux and Ito, and Canterini and Siegel, developed geometric representations of Pisot substitutions~\cite{en:AI,en:CanS}. Durand and Petite showed that a unimodular Pisot substitution subshift is measurably conjugate to a domain exchange that is a finite extension of a torus translation~\cite{en:DP}. For geometric representations in the nonunimodular case, see Siegel~\cite{en:Sie} and Minervino and Thuswaldner~\cite{en:MT}. Nakaishi's preprint studies the conjecture using Rauzy fractals and the prefix--suffix automaton~\cite{en:Nakaishi}.

Barge and Kwapisz studied geometric coincidence criteria for unimodular Pisot tiling flows~\cite{en:BK}. Baker, Barge and Kwapisz extended geometric realization to the nonunimodular case~\cite{en:BBK}. Barge, Štimac and Williams showed that an irreducible Pisot tiling flow has pure discrete spectrum if, for some distinct letters $a,b$, the balanced pair algorithm starting from $(ab,ba)$ terminates with coincidence~\cite[Corollary~3.3]{en:BSW}. For changes in tile lengths, Clark and Sadun gave a sufficient condition for the resulting tiling flows to be topologically conjugate~\cite[Theorem~3.1]{en:CS}. Our comparison applies to any two fixed cycles. The conflicting growth estimates come from fibres of the ancestral phase map.

\section{Discrepancy and a continuous transfer function}\label{en:sec:prelim}
Throughout Sections~2--6, $\sigma$ satisfies the irreducible Pisot hypotheses of Theorem~\ref{en:thm:main}, with the nonerasing convention of Section~1. We work with $d\ge2$ until the final paragraph, where the one-letter case is treated separately.

By primitivity there is an integer \(s\ge1\) for which every \(\sigma^s(a)\) contains all \(d\) letters. In particular, the minimum length of an \(ns\)-th image is at least \(2^n\). Centre progressively longer such images at the origin and pass to a subsequence in the compact product \(\mathcal A^{\mathbb Z}\). Every finite window of the limit is legal, so \(X\ne\varnothing\).

Every positive shift orbit in \(X\) is dense. To see this, suppose that \(w\) occurs in \(\sigma^j(a)\) and put \(r=j+s\). Then every \(r\)-th image contains \(w\). Any sufficiently long legal word occurs within an image of order at least \(r\), since there are only finitely many smaller images. In its decomposition into \(r\)-th images, an interval of length greater than \(2\max_a|\sigma^r(a)|\) contains one complete image. Thus occurrences of \(w\) have bounded gaps in every \(x\in X\).

When the non-Perron eigenvalues have modulus less than one, Adamczewski's balance theorem bounds the difference in each letter count between two equal-length factors of a primitive substitution fixed point~\cite[Theorem~13(i)]{en:Adam}. Here we estimate the deviation from the Perron frequencies directly for every legal word.

\begin{lemma}\label{en:lem:balance}
Equip $\mathbb R^d$ with the Euclidean norm. There is a constant \(B\) such that \(\|[w]-|w|f\|\le B\) for every legal word \(w\).
\end{lemma}
\begin{proof}
Put \(P=I-f\mathbf1^{\mathsf T}\), where \(\mathbf1\) is the column of ones. Since \(M\) has simple spectrum and \(Pf=0\), there are \(A<\infty\) and \(0<\theta<1\) such that \(\|PM^j\|\le A\theta^j\) for all \(j\ge0\). Consider a cut in \(\sigma^n(a)\) immediately before a letter. Its prefix consists of complete images and the proper prefix of one more image. Iterating this decomposition within the finite substituted word gives the following count-vector form of the Dumont--Thomas prefix expansion~\cite{en:DT} (compare the fixed-point formulation in~\cite[Theorem~26]{en:Adam})
\[
             z_0+Mz_1+\cdots+M^{n-1}z_{n-1}.
\]
Each \(z_j\) is the count of a proper prefix of a one-letter image, so these vectors lie in one finite set. Applying \(P\) gives a uniform bound by a geometric series. For a cut at the very end the count is \(M^ne_a\), which has the same uniform bound after applying \(P\). Subtract the two prefix counts at the ends of any occurrence of \(w\). The result after applying \(P\) is \([w]-|w|f\).
\end{proof}

\begin{lemma}\label{en:lem:transfer}
There is a continuous \(u:X\to\mathbb R^d\) such that
\begin{equation}\label{en:eq:transfer}
                   u(Tx)-u(x)=e_{x(0)}-f .
\end{equation}
\end{lemma}
\begin{proof}
We apply the Gottschalk--Hedlund theorem coordinatewise~\cite[p.~135, Theorem~14.11]{en:GH}. Let \(a:X\to\mathbb R\) be continuous with uniformly bounded forward sums. The map \(D(x,s)=(Tx,s+a(x))\) has a forward orbit contained in a compact strip. Its closure contains a minimal nonempty compact forward-invariant set \(K\). The projection of \(K\) is all of \(X\) by minimality of the base dynamics. If \((x,s),(x,t)\in K\), vertical translation \(V\) by \(t-s\) commutes with \(D\). Thus \(K\cap V^{-1}K\) is nonempty, compact and forward-invariant. Minimality gives \(VK\subset K\). The vertical coordinate on \(K\) is bounded, so \(t-s=0\). Projection now identifies \(K\) homeomorphically with \(X\). Writing \(K\) as the graph of \(g\) gives \(g(Tx)-g(x)=a(x)\). For \(a(x)=\mathbf1_{\{x(0)=i\}}-f_i\), the sums are bounded by Lemma~\ref{en:lem:balance}. Putting the resulting functions together gives~\eqref{en:eq:transfer}.
\end{proof}

\section{Growth of lattice cycles}\label{en:sec:alg}

Assume $d\ge2$, and write $e_i$ for the $i$th coordinate vector of $\mathbb Z^d$.
A word gives a lattice path by prescribing its successive coordinate steps. Two
words with the same letter counts give paths with the same endpoints when started
at the same vertex. Their difference is a cycle which still records the order of
the letters. We shall prove that, for any two nonzero cycles, the ratio of the
total variations of their iterated images is bounded above and below, uniformly
in the number of substitutions.

\subsection{Substitution on edges}

Put $R=\mathbb Q[X_1^{\pm1},\ldots,X_d^{\pm1}]$, let
$\mathbb F=\operatorname{Frac}(R)$, and set $X^u=\prod_i X_i^{u_i}$.
Identify $X^ue_i$ with the oriented edge from $u$ to $u+e_i$. Finite rational
edge chains then form the module $R^d$. For $C=(C_i)$ write
\[
 \partial C=\sum_i(X_i-1)C_i,\qquad
 \|C\|_1=\sum_i\sum_{u\in\mathbb Z^d}|[X^u]C_i|.
\]
For a scalar Laurent polynomial use the same norm without the sum over $i$.
Write $[w]$ for the column of letter counts of $w$, and $[u;w]$ for the path
spelling $w$ from $u$. Then $\partial[u;w]=X^{u+[w]}-X^u$.

Substitution subdivides an edge of type $j$ according to the word $\sigma(j)$.
To retain both the type and the initial vertex of each new edge, put
\begin{equation}\label{en:eq:alg-jac}
 J_{ij}=\sum_{\sigma(j)=p\,i\,s}X^{[p]},\qquad
 \alpha(X^u)=X^{Mu},\qquad S C=J\alpha(C).
\end{equation}
The sum counts every occurrence of $i$ in $\sigma(j)$. By the product rule for Fox derivatives~\cite[pp.~550--551]{en:Fox}, $J_{ij}$ is the abelianization of the derivative of $\sigma(j)$ with respect to $i$. Substituting $X_k=e^{-2\pi\mathrm i\xi_k}$ and transposing gives the generating matrix of the spectral cocycle of Bufetov and Solomyak~\cite[Eq.~(3.1)]{en:BS}. Thus
$S(X^ue_j)=[Mu;\sigma(j)]$ and $J(1,\ldots,1)=M$. Taking the boundary
of the image of a single edge gives $\partial S=\alpha\partial$ by linearity.
Since the characteristic polynomial of $M$ is irreducible and has the nonzero
root $\beta$, its constant term is nonzero. Thus $M$ is injective on the lattice,
$\alpha$ extends to a field embedding of $\mathbb F$ into itself, and $S$ extends
to $\mathbb F^d$ with $S(aC)=\alpha(a)SC$. Also $\det J(1,\ldots,1)=\det M\ne0$,
so $J$ is invertible over $\mathbb F$ and $S$ is injective. We use only the injectivity of $\alpha$. When $|\det M|>1$, the image $M\mathbb Z^d$ is a proper sublattice.

\begin{theorem}[Cycle comparison]\label{en:thm:compare}
Let $C,D\in R^d$ be finite cycles, with $C\ne0$. There exists $K>0$ such that,
for every $n\ge0$,
\begin{equation}\label{en:eq:alg-comparison}
                 \|S^nD\|_1\le K\|S^nC\|_1 .
\end{equation}
\end{theorem}

We first show that $C,SC,\ldots,S^{d-2}C$ form a basis of the cycle space over
$\mathbb F$. This requires division by polynomials. To recover an estimate for the
coefficient norm, we must then control the denominator. Both steps use the
linear functional
\[
                         h(u)=\ell u,\qquad h(Mu)=\beta h(u).
\]
It is injective on $\mathbb Z^d$. Indeed, $\{v\in\mathbb Q^d:\ell v=0\}$
is a rational $M$-invariant subspace and is proper since $\ell\ne0$. If it were
nonzero, extending one of its bases to a basis of $\mathbb Q^d$ would put $M$
in block triangular form, contrary to the irreducibility of its characteristic
polynomial.

\subsection{Conjugates and invariant subspaces}

\begin{lemma}\label{en:lem:alg-conjugates}
Let $1\le r\le d-2$ and let $\theta_1,\ldots,\theta_r$ be any roots of the minimal polynomial of $\beta$, including $\beta$ itself and allowing repetitions. For every integer $k\ge0$ one has
$\beta^k\theta_1\cdots\theta_r\notin\mathbb Q$.
\end{lemma}
\begin{proof}
The characteristic polynomial of $M$ is the minimal polynomial of $\beta$;
in characteristic zero it has $d$ distinct roots. Some root $\gamma$ is absent
from $\beta,\theta_1,\ldots,\theta_r$. Choose a Galois automorphism of the
splitting field carrying $\gamma$ to $\beta$. It carries every factor of the
product to a root of modulus less than one. Since $r\ge1$, the image of the
product has modulus less than one. The original product is a nonzero algebraic
integer. If rational, it would be a nonzero integer fixed by the automorphism.
\end{proof}

\begin{proposition}[A cyclic basis for the cycle space]\label{en:prop:alg-basis}
For every $0\ne C\in R^d$, the vectors $C,SC,\ldots,S^{d-2}C$ are linearly
independent over $\mathbb F$. If $\partial C=0$, they form a basis of
$\ker(\partial:\mathbb F^d\to \mathbb F)$.
\end{proposition}
\begin{proof}
Suppose that $W\subset \mathbb F^d$ is forward invariant under $S$, of dimension
$1\le r\le d-2$. Clear denominators in a basis of $W$ to obtain a matrix
$B\in\operatorname{Mat}_{d\times r}(R)$ of column rank $r$. Since $S(W)\subset W$,
there exists $H\in\operatorname{Mat}_{r\times r}(\mathbb F)$ with $J\alpha(B)=BH$.

For an $r$-element row set $I$ take the rows in increasing order and write
$P_I=\det B_{I,*}$. The column $P=(P_I)$ has a nonzero entry. By Cauchy--Binet,
\[
 \sum_{|K|=r}\det(J_{I,K})\,\alpha(P_K)
      =\det\bigl((J\alpha(B))_{I,*}\bigr)
      =\det H\cdot P_I .
\]
The matrix of minors on the left is the exterior power $\bigwedge^r J$.
The ring $R$, being a polynomial ring localized at its monomials, is a unique
factorization domain. Divide the entries of $P$ by their greatest common
divisor $g$, writing $P=gQ$. The coordinates of $Q$ have no common nonunit
factor, and
\begin{equation}\label{en:eq:alg-exterior}
     (\bigwedge^r J)\alpha(Q)=aQ,\qquad
                 a=\frac{g\det H}{\alpha(g)}\in \mathbb F .
\end{equation}
In fact $a\in R$. Since the left side has entries in $R$, the denominator of
$a$ in lowest terms divides every coordinate of $Q$ and is therefore a unit.
In particular $a(1,\ldots,1)$ is rational. The leading-coefficient identity below will show that this value is nonzero.

Direct evaluation at $(1,\ldots,1)$ loses information if all the coordinates of
$Q$ vanish there. Instead substitute $X_i=\exp(\ell_i t)$, defining a ring map
$\mathcal E:R\to\mathbb C[[t]]$. This map is injective. Indeed, for distinct
$u_1,\ldots,u_s$, if $\sum_j c_j\exp(h(u_j)t)=0$, its first $s$ coefficients
give $\sum_j c_jh(u_j)^m=0$ for $0\le m<s$. The heights $h(u_j)$ are distinct,
so the Vandermonde determinant is nonzero and all $c_j$ vanish. Moreover
$h(Mu)=\beta h(u)$ gives $\mathcal E(\alpha b)(t)=\mathcal E(b)(\beta t)$ for $b\in R$.

Let $v\ne0$ be the first nonzero coefficient of $\mathcal E(Q)$, occurring
in degree $k$. In degree $k$ only the constant terms of the matrix and scalar
multipliers contribute to~\eqref{en:eq:alg-exterior}. Thus
\[
            \beta^k(\bigwedge^r M)v=a(1,\ldots,1)v .
\]
The eigenvalues of $M$ over $\mathbb C$ are distinct. Wedges of $r$ vectors
from an eigenbasis form an eigenbasis of $\bigwedge^r M$, with eigenvalues equal
to products of $r$ conjugates of $\beta$. This puts the rational number
$a(1,\ldots,1)$ in the form excluded by Lemma~\ref{en:lem:alg-conjugates}.
There is consequently no forward invariant subspace of dimension between $1$ and $d-2$.

If $C,SC,\ldots,S^{d-2}C$ were dependent, let $S^rC$ be the first term in
the span of its predecessors. Since $C\ne0$ we have $1\le r\le d-2$, and the
first $r$ terms span a forward invariant subspace of dimension $r$.
This is impossible. For $d=2$ the list consists of $C$ alone. Finally,
$\partial:\mathbb F^d\to \mathbb F$ is nonzero, so its kernel has dimension $d-1$.
If $\partial C=0$, the identity $\partial S=\alpha\partial$ places every
iterate in this kernel, proving the proposition.
\end{proof}

\subsection{Division in a finite height interval}

\begin{lemma}\label{en:lem:alg-band}
For every $0\ne A\in R$ and finite chain $D\in R^d$, there exists
$H=H(A,D)>0$ such that for every $n\ge0$,
\[
           \|S^nD\|_1\le H\,\|\alpha^n(A)S^nD\|_1 .
\]
\end{lemma}
\begin{proof}
We may assume $D\ne0$. Project $X^ue_i$ onto the oriented real interval
$[h(u),h(u)+\ell_i]$, and choose $[b_-,b_+]$ containing all the intervals
of $D$. The image of each edge advances in the positive direction and has
total length $\beta$ times the length of the edge. Hence every initial vertex
in the support of $S^nD$ has height in $I_n=[\beta^n b_-,\beta^n b_+]$.

As $h$ is injective on the lattice, $A$ has a unique term $cX^z$ of least
height. Write $A=cX^z(1+E)$, and choose $\delta>0$ so that all terms of $E$
have height at least $\delta$; for $E=0$ any $\delta>0$ will do. Choose a
positive integer $m$ with $m\delta>b_+-b_-$ and put
\[
    V=c^{-1}X^{-z}\sum_{j=0}^{m-1}(-E)^j,\qquad VA=1-(-E)^m.
\]
This choice of $V$ precedes iteration. Every edge in
$\alpha^n((-E)^m)S^nD$ starts at height at least
$\beta^n(b_-+m\delta)>\beta^nb_+$. Thus, if $\Pi_n$ retains only edges
whose initial vertices have height in $I_n$, we have the exact identity
\[
          S^nD=\Pi_n\bigl(\alpha^n(V)\alpha^n(A)S^nD\bigr).
\]
The projection is contractive in the coefficient norm, and the convolution
norm is at most the product of the two norms. Since $M$ is injective on the
lattice, $\|\alpha^n(V)\|_1=\|V\|_1$. Take $H=\|V\|_1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{en:thm:compare}]
Express $D$ in the basis of Proposition~\ref{en:prop:alg-basis} and clear a common
denominator. There are $0\ne A\in R$ and $U_j\in R$ such that
\[
   AD=\sum_{j=0}^{d-2}U_j S^jC,\qquad
   \alpha^n(A)S^nD=\sum_{j=0}^{d-2}\alpha^n(U_j) S^{n+j}C .
\]
The second identity follows by semilinearity. Put $N=\max_i|\sigma(i)|$.
An edge produces at most $N$ edges, so $\|S^j Z\|_1\le N^j\|Z\|_1$.
Apply Lemma~\ref{en:lem:alg-band} to the left side and the convolution inequality
to each term on the right to obtain
\[
  \|S^n D\|_1
     \le H\sum_{j=0}^{d-2}\|U_j\|_1 N^j\,\|S^n C\|_1 .
\]
This proves the result with $K=1+H\sum_{j=0}^{d-2}\|U_j\|_1 N^j$.
\end{proof}

\section{A phase factor on the natural extension}\label{en:sec:geom}

Throughout this section $d\ge2$. Fix positive Perron tile lengths $\ell$, and write
$h(v)=\ell v$, $L=h(f)$, $h_-=\min_i\ell_i$ and $H=\max_i\ell_i$.
We regard $\Omega=\Omega_\ell$ as a space of labelled tilings of the line.
In $U=[x,s]$, tile zero starts at $-s$ and the labels to its right, including its own,
are $x(0),x(1),\ldots$. The flow $\tau_t$ moves every left endpoint to the left by $t$.

\subsection{The phase of a translated tiling}
Let $u$ be the continuous function from Lemma~\ref{en:lem:transfer}, so that
$u(Tx)-u(x)=e_{x(0)}-f$. Project $-u$ onto $\ker h$ along $f$. The resulting function satisfies
\[
 b(x)=-u(x)+h(u(x))f/L,\qquad
 b(Tx)-b(x)=\ell_{x(0)}f/L-e_{x(0)} .
\]
Consequently
\[
 \vartheta([x,s])=b(x)+sf/L\pmod{\mathbb Z^d}
\]
defines a continuous phase on the torus $\mathbb T^d=\mathbb R^d/\mathbb Z^d$.
Changing the suspension representative adds a lattice vector; translation by $t$
adds $tf/L$.

This phase gives a common lattice coordinate system for all tile beginnings in tilings
of the same phase. Suppose two tiles start at $a,a'$ and let their labels be read in
the sequences $x,y$ obtained by designating these tiles as tile zero. If the two
tilings have the same phase, then $\vartheta([x,-a])=\vartheta([y,-a'])$, whence
\begin{equation}\label{en:eq:g-offset}
 z=b(y)-b(x)+(a-a')f/L\in\mathbb Z^d,\qquad h(z)=a-a'.
\end{equation}
Irreducibility makes $h$ injective on $\mathbb Z^d$. Indeed, the rational span of the coordinates of $\ell$ is closed under multiplication by $\beta$. Multiplying any nonzero coordinate by $1,\beta,\ldots,\beta^{d-1}$ gives $d$ rationally independent numbers. Thus the $d$ coordinates of $\ell$ are rationally independent. Applying the same argument to $M^{\mathsf T}$ proves rational independence of the coordinates of $f$.

For $|a-a'|\le R$, compactness of $b(X)$ bounds the integer vector in
\eqref{en:eq:g-offset}. The possible real differences therefore form a finite set
$\Delta_R$. In particular any two distinct tile beginnings in any collection of
tilings of common phase are at least $\delta$ apart, for some $\delta>0$ independent
of the collection. One may take the minimum of $1$ and the absolute values of the
nonzero members of $\Delta_1$. Relative to any one beginning $o$, each actual
beginning is uniquely $o+h(v)$ for $v\in\mathbb Z^d$. A tile with label $i$ at that
point determines the lattice edge $(v,i)$.

Apply $\sigma$ to every letter of $x$, putting the first letter of $\sigma(x(0))$ at
position zero, and call the resulting sequence $\sigma_*x$. Each of its finite
subwords lies in the image of a legal word and is thus legal. Nonempty letter images
give continuity. The tiles in $\sigma(i)$ have total length $\beta\ell_i$. Hence
inflation and subdivision induce a continuous map
\[
 \Phi[x,s]=[\sigma_*x,\beta s],\qquad \Phi\tau_t=\tau_{\beta t}\Phi.
\]
This formula respects the suspension identifications since $\sigma_*(Tx)=T^{|\sigma(x(0))|}\sigma_*x$, and the substituted word has total tile length $\beta\ell_{x(0)}$. The suspension is compact and metrizable. It is obtained from the compact band
$0\le s\le\ell_{x(0)}$ by identification of its two ends, with the positive lower bound
on tile lengths giving local tiling coordinates. Minimality of $T$ implies that every
suspension orbit is dense. Since $\beta t$ ranges over $\mathbb R$ as $t$ does, $\Phi(\Omega)$ is a nonempty compact translation-invariant subset, hence all of $\Omega$.

Anderson and Putnam represent a class of substitution tiling spaces by stationary inverse limits~\cite{en:AP}. To record the phase of every ancestor, we take the inverse limit
\begin{align*}
 \widehat\Omega&=\{(U_0,U_1,\ldots)\in\Omega^{\mathbb N_0}:
                              \Phi U_{j+1}=U_j\}, &
 \pi(U)&=U_0,\\
 (\phi_tU)_j&=\tau_{t/\beta^j}U_j, &
 FU&=(\Phi U_0,U_0,U_1,\ldots).
\end{align*}
Here $F$ is a homeomorphism and $F\phi_t=\phi_{\beta t}F$. The flow $\phi$ is
minimal as well. An orbit closure projects onto $\Omega$ at every level, since its
projection contains an entire dense orbit. Given a history $V$, requiring $U_j=V_j$
in this closure defines nested nonempty closed sets. Compactness gives a point
satisfying all the requirements.

In $(\mathbb T^d)^{\mathbb N_0}$ put
\begin{equation}\label{en:eq:g-group}
 \rho(t)=\bigl(tf/(L\beta^j)\bmod\mathbb Z^d\bigr)_{j\ge0},
 \qquad G=\overline{\rho(\mathbb R)} .
\end{equation}
Choose a history $O$ and put $p(U)_j=\vartheta(U_j)-\vartheta(O_j)$. The dense orbit
of $O$ maps onto $\rho(\mathbb R)$. Continuity and compactness therefore give $p(\widehat\Omega)=G$, and
$p(\phi_tU)=p(U)+\rho(t)$. A flow-invariant probability on $G$ is invariant under
the dense subgroup $\rho(\mathbb R)$. Testing against continuous functions gives
invariance under all of $G$, so the probability is normalized Haar measure $m$.
In particular $m$ is ergodic.

The map $A(g)=(Mg_0,g_0,g_1,\ldots)$ takes $\rho(t)$ to $\rho(\beta t)$. The relation $Mg_{j+1}=g_j$ holds on the dense subgroup and hence throughout $G$. Deleting the first coordinate therefore gives a continuous inverse to $A$ on $G$. Computing directly for $U=\phi_tO$ and extending by density gives
\begin{equation}\label{en:eq:g-aff}
 p(FU)=A_*p(U),\qquad A_*g=Ag+p(FO).
\end{equation}
This affine homeomorphism preserves $m$. It is the simultaneous retention of all
ancestor coordinates that makes inflation invertible, including when $|\det M|>1$.

\subsection{Common tiles in finite fibres}
Equality of tiles includes equality of their labels and of their left endpoints.
For each label $i$ and each continuous, compactly supported $k:\mathbb R\to\mathbb R$, consider the observation
\[
 U\longmapsto \sum_{s\text{ a left endpoint of type }i\text{ in }U} k(s).
\]
These observations are continuous. In a local suspension chart only a bounded number of tiles
can meet the support, their candidate endpoints vary continuously with the clock,
and a change of representative merely reindexes the sum. They separate tilings
because the labelled beginnings determine the tiling. The existence of a beginning
with a prescribed label in an open interval is an open condition.

\begin{lemma}\label{en:lem:g-regular}
The cardinalities of the fibres of $p$ are uniformly bounded. There is an integer
$c\ge1$ such that almost every phase has exactly $c$ histories, any two of which
have no common tile at level zero.
\end{lemma}
\begin{proof}
Take $R=1+H$. At a fixed level of histories in one fibre, select a left endpoint
$o$ within $H$ of the origin in one tiling. In every tiling at this level the
labelled beginnings in $[-R,R]$ form a subset of
$(o+\Delta_{R+H})\times\mathcal A$. There are at most $B=2^{d|\Delta_{R+H}|}$
possible windows, independently of the level and of the fibre.

If one fibre contained $B+1$ distinct histories, some pair would agree in the window
at each level. A fixed pair would then agree there for arbitrarily large levels $n$.
After subdivision to level $k\le n$ these two histories agree in labelled beginnings
on $[-\beta^{n-k},\beta^{n-k}]$: the extra width $H$ accounts for every parent tile
that could meet $[-1,1]$. Let $n$ tend to infinity through the selected levels.
The two tilings agree at level $k$ for every $k$, a contradiction.
The set of phases with at least $j$ preimages is a countable union of compact sets:
take $j$ points in one fibre at mutual distances at least $1/r$, project to $G$,
and take the union over $r$. The fibre cardinality is thus Borel and
translation-invariant. Ergodicity makes it constant almost everywhere.

Suppose distinct histories $U,V$ in one fibre share a level-zero tile with the
physical origin in its interior. Fix $k$. For $n\ge k$ the tilings $(F^nU)_k,(F^nV)_k$
contain the same $(n-k)$-fold subdivision of that tile and hence agree on a window
about zero expanding indefinitely in both directions. If
$\operatorname{dist}(F^nU,F^nV)$ failed to tend to zero, compactness would give
different limits along a common subsequence. All compactly supported observations
at every level agree at the two limits, which is impossible.

Let $E_\epsilon$ be the set of phases having two distinct histories at distance
at most $\epsilon$. Imposing the additional lower bound $1/r$ on the distance
and taking a countable union shows that $E_\epsilon$ is Borel. Finite fibres
give $m(E_{1/r})\downarrow0$. The phase of the asymptotic pair just described
belongs to every $\liminf_n A_*^{-n}E_{1/r}$, since $F$ preserves distinctness.
By \eqref{en:eq:g-aff} the measure of each such lower limit is at most $m(E_{1/r})$.
All phases allowing such a common tile about the origin lie in the Borel null set $\bigcap_{r\ge1}\liminf_n A_*^{-n}E_{1/r}$.
The interior of any common tile contains a rational point, so a countable union
of rational-time translates gives the assertion everywhere along the tilings.
\end{proof}

\section{Almost every phase has one preimage}\label{en:sec:geogrowth}

\begin{theorem}\label{en:thm:phase}
For Haar-almost every $g\in G$, the fibre $p^{-1}(g)$ is a singleton.
\end{theorem}

For the relation between typical fibre cardinality of the maximal equicontinuous factor and pure point spectrum, see Barge and Kellendonk~\cite{en:BKell} and Barge~\cite{en:Rank}. We bound the multiplicity $c$ in two ways. Order all the histories in each typical fibre as a tuple, and take the closure of the resulting set of tuples. At some exceptional phase, two limiting tuples have different endpoint counts. Comparing them gives a nonzero cycle whose total variation after $n$ inflations is $o(\beta^n)$. If $c>1$, two distinct histories in a typical fibre give another cycle whose total variation is bounded below by a positive constant times $\beta^n$. Both cycles belong to the space in Theorem~\ref{en:thm:compare}.

\subsection{Complete-fibre counts and exceptional phases}
Let $G_*$ consist of phases $g$ such that, for every $j\in\mathbb Z$, the fibre
over $A_*^jg$ has $c$ histories and any two distinct histories in it have disjoint
sets of level-zero tiles. Lemma~\ref{en:lem:g-regular} gives $m(G_*)=1$. These
conditions are measurable: pairs of histories at distance at least $1/r$ sharing
a labelled beginning in $[-k,k]$ form a compact set in the fibre product;
project and take the union over $k,r$. The set $G_*$ is invariant under $A_*$
and every translation $\rho(t)$, using
$A_*^j(g+\rho(t))=A_*^jg+\rho(\beta^jt)$.

For $g\in G_*$, order all histories in its fibre as a $c$-tuple and retain the
phase $g$ as an additional coordinate. Let
$\mathcal K\subset G\times\widehat\Omega^c$ be the closure of all such orderings,
and write $\gamma:\mathcal K\to G$ for the phase projection. Its image is closed
and contains the full-measure set $G_*$, so it is all of $G$. Among tilings
with a common phase, having no common tile is a closed condition. Indeed,
if a limiting pair shared an $i$-tile at $s$, each approximating tiling would
have an $i$-tile beginning in $(s-\delta/3,s+\delta/3)$. The two beginnings
would be less than $\delta$ apart and so equal. Every limiting tuple thus still
has pairwise disjoint sets of level-zero tiles. In particular its $c$ histories
are distinct and exhaust the fibre whenever its phase belongs to $G_*$.
At other phases, each limiting tuple still has $c$ distinct members, but they may form only a proper subset of the fibre. In fact the same closure is obtained by admitting all enumerations of fibres of cardinality exactly $c$. To see this, approximate the phase of such a fibre by phases in $G_*$, using full support of Haar measure. A convergent subsequence of their enumerations has $c$ distinct limits by the preceding separation argument. These limits exhaust the given fibre, and permuting their order gives any prescribed enumeration.

Write $\mathcal Y=\{(P,Q)\in\mathcal K^2:\gamma(P)=\gamma(Q)\}$. This is a
compact space; translation and inflation act componentwise on both $\mathcal K$
and $\mathcal Y$, and we again write $\phi_t,F$ for the induced maps. For
$P\in\mathcal K$ let $m_P(s,i)$ count the level-zero tilings in $P$ with an
$i$-tile beginning at $s$. Two tuples over the same $g\in G_*$ differ only by a
permutation and therefore have the same counts everywhere.

\begin{lemma}\label{en:lem:g-detect}
There is a closed set $\mathcal B\subset\mathcal Y$ with the following properties.
If $m_P(s,i)\ne m_Q(s,i)$ for some $-\ell_i\le s\le0$, then $(P,Q)\in\mathcal B$.
Moreover
\begin{equation}\label{en:eq:g-occup}
 \lim_{T'\to\infty}\ \sup_{y\in\mathcal Y}
     \frac{1}{T'}\int_0^{T'}{\bf1}_{\mathcal B}(\phi_t y)\,dt=0.
\end{equation}
\end{lemma}
\begin{proof}
Write $v_+=\max(v,0)$. For $q>0$ use the continuous observations
\[
 H_{q,b,i}(P)=\sum_s m_P(s,i)(q-|s-b|)_+ .
\]
Take $2r<\delta$ and a finite set $J$ whose open $r/2$-neighbourhood covers
$[-H,0]$. Let $\mathcal B$ be the union, over $b\in J$ and $i\in\mathcal A$,
of the closed sets $\{|H_{r,b,i}(P)-H_{r,b,i}(Q)|\ge r/2\}$.
Given the $s$ in the statement, choose $|s-b|<r/2$. The common phase
precludes a second distinct beginning within $r$ of $b$, and the counts at
$s$ differ by at least one. This proves the first assertion.

Every flow-invariant probability on $\mathcal Y$ projects to $m$. Over $G_*$
all observations of two tuples in a common fibre agree, so each such probability
gives zero mass to $\mathcal B$. If \eqref{en:eq:g-occup} failed there would be orbit
segments of increasing lengths whose empirical probabilities gave $\mathcal B$
mass at least some fixed $\epsilon>0$. Any weak limit is invariant, since a fixed time shift
$u$ changes the length-$T'$ average of a continuous function $v$ by at most
$2|u|\|v\|_\infty/T'$. If these empirical probabilities $\nu_j$ converge weakly to $\nu$ along a subsequence, closedness gives $\nu(\mathcal B)\ge\limsup_j\nu_j(\mathcal B)\ge\epsilon$, contradicting the vanishing of $\nu(\mathcal B)$.
\end{proof}

\begin{lemma}\label{en:lem:g-difference}
For every $\eta>0$ there are $(P,Q)\in\mathcal Y$, a label $i$, and $|s|<\eta$
such that $m_P(s,i)\ne m_Q(s,i)$.
\end{lemma}
\begin{proof}
Fix $P_0\in\mathcal K$. List its distinct tile beginnings in increasing order
as $(x_n)_{n\in\mathbb Z}$ and mark each with the integer vector
$a_n(i)=m_{P_0}(x_n,i)$. The successive gaps belong to the finite set
$\Delta_H\cap[\delta,H]$. In one tiling, let $w$ be the word read from tiles whose left endpoints lie in $[A,B)$. Its total tile length is the difference between the first left endpoints at or to the right of $B$ and $A$, respectively. It thus differs from $B-A$ by at most $2H$, even when $w$ is empty. The weight
$q_j={\bf1}_{i=j}-(f_i/L)\ell_j$ satisfies $qf=0$, so bounded discrepancy of legal
words gives $|w|_i=(f_i/L)h([w])+O(1)$, uniformly in the interval and tiling.
Consequently
\begin{equation}\label{en:eq:g-density}
 \sum_{A\le x_n<B} a_n(i)=\frac{cf_i}{L}(B-A)+O(1).
\end{equation}
This marked point set has no positive period. Indeed for a period $\lambda$,
summing over arbitrarily many consecutive periods in \eqref{en:eq:g-density} gives
$\lambda cf_i/L\in\mathbb Z_{>0}$ for every $i$, contrary to rational independence
of the $d\ge2$ coordinates of $f$.

Suppose now that every two tuples over a common phase agree in all counts in
$(-\eta,\eta)$. Each $H_{q,0,i}$ with $q\le\eta$ is constant on the fibres of
$\gamma$ and descends continuously to $G$, since $\gamma$ is a continuous
surjection from a compact space to a Hausdorff space. Take $r>0$ so that
$2r\le\eta$, $4r<\delta$, and any two unequal gap lengths differ by more than $2r$.
Compactness of $G$ gives $t>2r$ such that, for $q=r,2r$, all labels $i$ and all
real $s$,
\[
 |H_{q,0,i}(\phi_{s+t}P_0)-H_{q,0,i}(\phi_sP_0)|<r/4 .
\]
Indeed the finitely many descended functions are uniformly continuous, and
$\rho(t)$ returns arbitrarily late to any prescribed neighbourhood of zero.
For the latter assertion take differences along a convergent subsequence of
$\rho(nD)$ with $D$ as large as desired.

Set $s=x_n$ and select a positive component of $a_n$. The radius-$r$ observation
gives a beginning $x_{k(n)}$ within $r$ of $x_n+t$. As $4r<\delta$, it is the
only beginning even within radius $2r$. The difference of the two observations
at $x_n+t$ is therefore exactly $r a_{k(n)}(i)$; the corresponding difference
at $x_n$ is $r a_n(i)$. They are within $r/2$ of one another, so integrality gives
$a_{k(n)}=a_n$. For each $m$, apply the same estimate in reverse near $x_m-t$. There is a unique $x_n$ such that $|x_n+t-x_m|<r$. By uniqueness of the forward match, $k(n)=m$. Thus the matching is onto. Since $2r<\delta$, it is strictly increasing, so $k(n)=n+k$. Corresponding consecutive gaps differ by less than $2r$ and must agree by the choice of $r$. Hence $x_{n+k}-x_n$ is constant, and it is positive because $t>2r$. The marks recur exactly, giving the positive period already ruled out.
\end{proof}

\subsection{A cycle of subleading growth}
Fix $y=(P,Q)$, $u$ and $i_0$ from Lemma~\ref{en:lem:g-difference}, so that the two
counts at $(u,i_0)$ differ. By \eqref{en:eq:g-occup}, every sufficiently long time
interval contains a $t$ for which $\phi_ty\notin\mathcal B$. Choose two such times
$a<u<b$.

Say that a tile of label $i$ beginning at $s$ crosses $q$ if $s<q\le s+\ell_i$;
exactly one tile per tiling does so. At $q=a,b$, the crossing tiles in the two tuples
have the same labelled beginnings with multiplicity. Otherwise translating the cut
to zero gives a count discrepancy in $[-\ell_i,0]$, contrary to
Lemma~\ref{en:lem:g-detect}. Choose one of these beginnings $o$ as reference. For
each tiling $R$ let $\alpha_R,\omega_R$ be the first beginnings at or to the right
of $a,b$, respectively. The word between $\alpha_R$ and $\omega_R$ gives a lattice
chain $C_R$ starting at the unique $v$ satisfying $h(v)=\alpha_R-o$. Put
\[
 C=\sum_{R\in P}C_R-\sum_{R\in Q}C_R .
\]
The chain $C_R$ uses the half-open interval $[\alpha_R,\omega_R)$ and is zero when the two endpoints agree. The point $\alpha_R$ is the right endpoint of the tile crossing $a$, and likewise
for $\omega_R$ and $b$. The start vertices and end vertices cancel separately,
with multiplicity. Hence $\partial C=0$ even if the two cuts require different
matchings of the tilings.

The intervals selected by the two cuts are shown in Figure~\ref{en:fig:cuts}.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=0.95cm,y=0.72cm,>=stealth]
 \fill[black!9] (0.95,0) rectangle (2.25,0.48);
 \fill[black!9] (6.70,0) rectangle (7.70,0.48);
 \draw (0,0) rectangle (8.58,.48);
 \foreach \x in {2.25,3.57,4.59,5.75,7.70} {\draw (\x,0)--(\x,.48);}
 \draw[densely dashed] (.95,-.31)--(.95,.75) node[above] {$a$};
 \draw[densely dashed] (6.70,-.31)--(6.70,.75) node[above] {$b$};
 \draw (2.25,-.13)--(2.25,-.33) node[below] {$\alpha_R$};
 \draw (7.70,-.13)--(7.70,-.33) node[below] {$\omega_R$};
\end{tikzpicture}
\caption{Two cuts in one tiling. The selected word runs from $\alpha_R$ to $\omega_R$.
To pass from $[a,b)$ to this word, subtract the shaded interval at the left cut and add the shaded interval at the right cut.}
\label{en:fig:cuts}
\end{figure}

The cancellation is exact at every inflation. For $v\in\mathbb Z^d$, put
$s=\beta^n o+h(v)$ and write $(S^nC)(v,i)=[X^v](S^nC)_i$. Then
\begin{equation}\label{en:eq:g-cuts}
 (S^nC)(v,i)=
 {\bf1}_{[\beta^n a,\beta^n b)}(s)
       \bigl(m_{F^nP}(s,i)-m_{F^nQ}(s,i)\bigr).
\end{equation}
To see this, first fix a tiling $R$. The beginnings counted by its subdivided chain
are those in $[\beta^n\alpha_R,\beta^n\omega_R)$. The indicator of this interval is
\[
 {\bf1}_{[\beta^na,\beta^nb)}
 -{\bf1}_{[\beta^na,\beta^n\alpha_R)}
 +{\bf1}_{[\beta^nb,\beta^n\omega_R)}.
\]
Multiply this indicator identity by the indicator of a labelled beginning at $(s,i)$ in the full inflated tiling. The identity, being a difference of half-line indicators, also holds when the cuts
lie in the same parent tile. The second and third terms each see a tail of
the subdivision of a single parent. At each cut the matching of parents across the
two tuples is exact in position and label, so their tails cancel separately.
Since a physical beginning fixes a unique lattice coordinate relative to our
common reference, this proves \eqref{en:eq:g-cuts}. Taking $n=0$, $s=u$, $i=i_0$
shows that $C$ is nonzero.

Spread each coefficient in the subdivided chain over its physical interval by setting
\[
 V_n(t)=\sum_{v,i}|(S^nC)(v,i)|
 {\bf1}_{(\beta^no+h(v),\ \beta^no+h(v)+\ell_i]}(t).
\]
Its integral is at least $h_-\|S^nC\|_1$. Each tiling in the two tuples contributes
at most one tile at a fixed time, so $V_n(t)\le2c$. When $V_n(t)>0$,
\eqref{en:eq:g-cuts} gives a discrepancy at some $s$ with $s-t\in[-\ell_i,0]$.
Thus $\phi_t F^ny\in\mathcal B$ and $t\in[\beta^na,\beta^nb+H]$. It follows that
\begin{equation}\label{en:eq:g-slow}
 h_-\|S^nC\|_1
 \le 2c\int_{\beta^na}^{\beta^nb+H}{\bf1}_{\mathcal B}(\phi_t F^ny)\,dt
 =o(\beta^n).
\end{equation}
Take $T_n=\beta^n(b-a)+H$ and initial state $\phi_{\beta^na}F^ny\in\mathcal Y$. The estimate in~\eqref{en:eq:g-occup} is uniform over all initial states, and $T_n/\beta^n\to b-a$, so the integral is $o(\beta^n)$. The discrepancy, the cuts and the cycle $C$ itself were fixed before inflation.

\subsection{The cost of an overlap of positive length}

For self-affine tilings in which the translation vectors between tiles of the same type form a Meyer set, overlap coincidence is equivalent to pure point spectrum. For the corresponding algorithm see Akiyama and Lee~\cite{en:AL}. Here we estimate the norm of a cycle using two tiles whose descendants never coincide.
\begin{proof}[Proof of Theorem~\ref{en:thm:phase}]
Suppose $c\ge2$. Choose $g\in G_*$ and distinct histories $U,V$ over $g$.
In each level-zero tiling select the tile crossing zero. Both beginnings lie strictly
to the left of zero and both right endpoints lie at or to its right. The tiles
therefore overlap in an interval of positive length. Taking the beginning of the
first tile as reference, write the two beginnings as $0,h(z)$, their labels as
$i,j$, and let $I$ be a common interval of length $\lambda>0$. At every level
$n\ge0$ the two selected parents have disjoint sets of labelled descendant edges:
a common descendant would give $F^nU$ and $F^nV$ a common level-zero tile. Yet these histories lie over $A_*^ng\in G_*$ and remain distinct because $F$ is invertible, so they share no such tile.

Embed the two parents in a single cycle. Write $z=z^+-z^-$ coordinatewise and
choose words $v,w$ of letter-count vectors $z^-,z^+$, allowing the empty word.
From the lattice point $-z^-$ read the two words
\[
                       v\,i\,w\,j,\qquad  w\,j\,v\,i .
\]
Their paths have the same endpoint, so their difference is a cycle $D$.
The distinguished $i$-edge on the first path starts at $0$, and the distinguished
$j$-edge on the second starts at $z$. The auxiliary words $v,w$ may be chosen
freely since the construction takes place in the full lattice of letter paths.

At level $n$ give each descendant of the distinguished $i$-edge a weight equal to
the length of intersection of its physical interval with $\beta^n I$; give all
other lattice edges zero weight. The weight per edge is at most $H$. The total
weight on the first path is at least $\lambda\beta^n$. On the second path it is
zero. No descendant of the distinguished $j$-edge equals any positively weighted labelled lattice edge, and the portions of the path before or after this parent meet $\beta^n I$ at most at its endpoints. Pairing the weight with $S^nD$ gives
\[
                         H\|S^nD\|_1\ge\lambda\beta^n .
\]
But \eqref{en:eq:g-slow} provides a fixed nonzero cycle $C$, and
Theorem~\ref{en:thm:compare} gives
\[
                   \|S^nD\|_1\le K(C,D)\|S^nC\|_1=o(\beta^n).
\]
This contradiction proves $c=1$. Lemma~\ref{en:lem:g-regular} completes the proof.
\end{proof}

\section{From the phase flow to the two-sided shift}\label{en:sec:spectrum}

Suppose $d\ge2$. Fix a positive left Perron vector $\ell$ and put $L=\ell f$.
There are two maps to consider, the phase map $p:\widehat\Omega\to G$ and
the zeroth-coordinate projection $\pi:\widehat\Omega\to\Omega_\ell$.
The first is invertible on a set of full measure. The second is onto,
and for it we shall use the fact that pure point spectrum passes to factors.

\subsection{Word frequencies and invariant probabilities}

Fix a nonempty word $w$ of length $m$, and let $N_w(V)$ count its
occurrences wholly contained in the finite word $V$, with overlaps allowed.
Write $B_a=\sigma^k(a)$, $s_k=\min_a|B_a|$, $S_k=\max_a|B_a|$, and put
\[
  c_k(w)=\frac{\sum_a f_a N_w(B_a)}{\sum_a f_a |B_a|}.
\]
Write $\mathcal L_\sigma$ for the language. For fixed $k$, every sufficiently long legal word $V$ occurs in an iterate
of order at least $k$. Cutting this occurrence by its $k$-blocks leaves a
legal word $P$ of complete parent letters and at most two partial end blocks.
The end blocks contribute at most $2S_k$ possible starts. Each internal
boundary destroys at most $m-1$ starts in passing to the sum of within-block
counts. In particular the total error is bounded by
$2S_k+(m-1)(|P|+1)$. Moreover, $|V|-\sum_a [P]_a|B_a|$ lies between
$0$ and $2S_k$. The discrepancy estimate of Section~2 gives
$[P]_a=|P|f_a+O(1)$ uniformly, and $|P|\to\infty$ uniformly with $|V|$
for fixed $k$. Since $|P|/|V|\le 1/s_k$, it follows that
\[
 \limsup_{N\to\infty}\ \sup_{\substack{V\in\mathcal L_\sigma\\ |V|=N}}
 \left|\frac{N_w(V)}{N}-c_k(w)\right|\le\frac{m-1}{s_k}.
\]
The difference between the upper and lower limiting frequencies over all long legal words is therefore at most $2(m-1)/s_k$ for every $k$. Since $s_k\to\infty$, there is a single limiting frequency $p_w$. One can also count every start in $B_a$ by extending the block on the right with one fixed letter repeated indefinitely. Only its last $m-1$ starting positions can change the count. This convention changes $c_k(w)$ by at most $(m-1)/\sum_a f_a|B_a|\le (m-1)/s_k$, and gives the same limit.

Define the cylinder $C_w=\{x\in X:x(0)\cdots x(m-1)=w\}$ and write $V_N(x)=x(0)\cdots x(N-1)$. An occurrence started before $N$ but not wholly contained in $V_N(x)$ must start in the final $m-1$ positions. Thus for every $x\in X$ and $N\ge1$,
\[
 0\le \frac1N\sum_{j=0}^{N-1}\mathbf 1_{C_w}(T^jx)
       -\frac{N_w(V_N(x))}{N}\le\frac{m-1}{N}.
\]
The orbit averages converge uniformly to $p_w$. Integrating them against any shift-invariant probability gives that probability's mass on $C_w$, which must therefore be $p_w$. Shift invariance determines the masses of all translated cylinders. Finite unions of cylinders on finite intervals form a generating algebra, so the invariant probability is unique. A weak limit of orbit averages of point masses on the nonempty compact shift space supplies existence. Denote this measure by $\mu$.

Write $r(x)=\ell_{x(0)}$ for the
roof. The vector-valued function $u$ of Lemma~\ref{en:lem:transfer} gives
$b_0(x)=\ell u(x)$ with $b_0(Tx)-b_0(x)=r(x)-L$. This height correction defines a
map to the suspension of constant roof $L$, given by
\begin{equation}\label{en:eq:spec-constant}
 E:\Omega_\ell\longrightarrow\Omega_L,\qquad
       E[x,v]_\ell=[x,v+b_0(x)]_L .
\end{equation}
The formula respects the quotient relation since
$v-r(x)+b_0(Tx)=v+b_0(x)-L$. Subtracting $b_0(x)$ gives the continuous inverse, and $E$ intertwines the real flows.

In $\Omega_L$ take the unique representative $[x,v]_L$ with $0\le v<L$
and put $q_L([x,v]_L)=x$. The map from the half-open strip to the suspension
is a continuous bijection of standard Borel spaces, so its inverse is Borel.
If $\theta_t$ denotes the constant-roof flow, then pointwise
\[
                    q_L\theta_L=Tq_L .
\]

For the corresponding constant-roof assertion, let $\zeta$ be any
flow-invariant probability on $\Omega_L$, and use the representative
$[x,v]_L$ with $0\le v<L$. Its base marginal is shift-invariant by
$q_L\theta_L=Tq_L$, hence equals $\mu$. For continuous $H$, its one-period
time integral from $[x,v]_L$ is
\[
 \int_v^L H([x,s]_L)\,ds+\int_0^v H([Tx,s]_L)\,ds.
\]
Under integration against $\zeta$, time-$L$ invariance allows us to replace
$Tx$ by $x$ in the second integral, since the height is unchanged at
time $L$. By flow invariance the resulting identity is
$\int H\,d\zeta=L^{-1}\int_X\int_0^L H([x,s]_L)\,ds\,d\mu(x)$.
The normalized product on the right is invariant by splitting at the
crossing time, proving existence and uniqueness. Denote the constant-roof probability by $\xi$. Its transport $\nu_\ell=(E^{-1})_*\xi$ is the unique invariant probability on $\Omega_\ell$.

\subsection{Haar measure on the phase group}

Write $R_tg=g+\rho(t)$. As shown in Section~\ref{en:sec:geom}, Haar probability $m$ is the unique invariant probability for this flow.

Let $G_1=\{g:\#p^{-1}(g)=1\}$. By Theorem~\ref{en:thm:phase}, $m(G_1)=1$.
This is a Borel set. Fix a compatible metric on the history space. For each
$n\ge1$ the set of phases admitting two histories at distance at least
$1/n$ is compact, being the continuous image of a closed subset of
$\widehat\Omega^2$. The union of these sets is $G\setminus G_1$.
Since $p\phi_t=R_tp$ and the flows are invertible, $\phi_t$ maps the fibre
over $g$ bijectively onto the fibre over $R_tg$. Thus $G_1$ is invariant
under every $R_t$.

For $g\in G_1$ let $s(g)$ be its unique preimage. For closed
$K\subset\widehat\Omega$ we have $s^{-1}(K)=G_1\cap p(K)$, so $s$ is
measurable. Uniqueness gives $s(R_tg)=\phi_t s(g)$. Consequently
$\widehat\nu=s_*(m|_{G_1})$ is an invariant probability on the history
space. Conversely, any invariant probability on that space projects to
$m$, and therefore gives full measure to $p^{-1}(G_1)$, where $s\circ p$
is the identity. It must equal $\widehat\nu$. It follows also that
$v\mapsto v\circ p$ is a unitary isomorphism from $L^2(G,m)$ onto
$L^2(\widehat\Omega,\widehat\nu)$ intertwining the Koopman operators for
all times.

The eigenfunctions of the phase flow that we need can be written explicitly.
For finitely supported sequences $(k_j)_{j\ge0}$ with $k_j\in\mathbb Z^d$
and for $g=(g_j)_{j\ge0}\in G$, put
\begin{equation}\label{en:eq:spec-characters}
 \chi_k(g)=\exp\!\left(2\pi\mathrm i\sum_{j\ge0}k_j\cdot g_j\right),
 \qquad
 \chi_k(R_tg)=
 \exp\!\left(\frac{2\pi\mathrm i t}{L}
             \sum_{j\ge0}\frac{k_j\cdot f}{\beta^j}\right)\chi_k(g).
\end{equation}
Both expressions are independent of the representatives of the circle
coordinates. The linear span of the $\chi_k$ is a unital algebra closed
under conjugation. Two distinct points differ in at least one circle
coordinate and are separated by the corresponding character.
Stone--Weierstrass gives uniform density in $C(G;\mathbb C)$ and hence
density in $L^2(G,m)$. Pulling these characters back by $p$ gives pure
point spectrum for the history flow.

\subsection{Projection and return to the shift}

The measure $\pi_*\widehat\nu$ is invariant on $\Omega_\ell$. By uniqueness it equals $\nu_\ell$.

For the spectral assertion a measurable measure-preserving factor suffices.
Let $W$ denote its pullback and let $\mathcal U_t,\mathcal V_t$ be the
Koopman operators of the source and the factor, respectively.
Then $W$ is an isometry and $\mathcal U_t W=W\mathcal V_t$. Taking
adjoints at time $-t$ gives $W^*\mathcal U_t=\mathcal V_tW^*$.
Thus $W^*$ sends a common eigenfunction to zero or to a common eigenfunction
of the same frequency. Since $W^*W=I$, the image under $W^*$ of a dense
span of eigenfunctions is dense in the target space. The argument applies
equally to $\mathbb R$- and $\mathbb Z$-actions. Taking $q=\pi$ first, we
obtain pure point spectrum for $(\Omega_\ell,\nu_\ell,\tau)$.

A common eigenfunction of the flow of frequency $\omega$ is an
eigenfunction of its time-$L$ map with eigenvalue $e^{\mathrm i\omega L}$.
Even if different frequencies give the same eigenvalue at time $L$, these functions still span a dense subspace. The map $q_LE$ intertwines
$\tau_L$ with $T$ and sends $\nu_\ell$ to $\mu$. The adjoint argument now
gives pure point spectrum for $(X,\mu,T)$. All eigenfunction identities
here are identities in the corresponding $L^2$ spaces.

The probability on the original suspension has a direct geometric
description. Integrating $b_0(Tx)-b_0(x)=r(x)-L$ against $\mu$ gives
$\int_Xr\,d\mu=L$. For every bounded Borel function $\psi$ we have
\begin{equation}\label{en:eq:spec-stripmeasure}
       \int_{\Omega_\ell}\psi\,d\nu_\ell
       =\frac1L\int_X\int_0^{r(x)}\psi([x,v]_\ell)\,dv\,d\mu(x).
\end{equation}
It suffices to check invariance on the right. For $0<t<\min_i\ell_i$
a point crosses at most one tile endpoint. Split the height integral
at $r(x)-t$ and use $T_*\mu=\mu$ in the term that crosses the roof.
Addition and inversion give invariance for every $t$, and uniqueness
proves~\eqref{en:eq:spec-stripmeasure}. More explicitly, in the representative
$0\le v<r(x)$ set $a_0=0$ and $a_{n+1}-a_n=r(T^nx)$ for $n\in\mathbb Z$.
At time $t$ the point $(x,v)$ is at $(T^nx,v+t-a_n)$, where
$a_n\le v+t<a_{n+1}$. The positive minimum of the tile lengths makes this
index well defined. A point arriving at an endpoint has height zero in the
new tile.

\begin{proof}[Completion of the proof of Theorem~\ref{en:thm:main}]
The argument applies to $d\ge2$ and to every choice of positive left
Perron vector $\ell$. If $d=1$, write $\sigma(a)=a^k$. Then $k=\beta\ge2$.
Since $|\sigma^n(a)|=k^n$, every constant window is legal and $X$ is a
singleton. Its unique probability is the point mass, and constants span
its $L^2$ space. For every $\ell_a>0$ the suspension is the circle
$\mathbb R/\ell_a\mathbb Z$ with its full translation flow. Normalized
arclength is its unique invariant probability, and the functions
$s\mapsto\exp(2\pi\mathrm i n s/\ell_a)$, $n\in\mathbb Z$, form a
Fourier orthonormal basis.
\end{proof}

\section*{Research notes and acknowledgments}
\addcontentsline{toc}{section}{Research notes and acknowledgments}

This paper owes much to the long history of research on Pisot substitutions. Work on Rauzy fractals, geometric coincidence and pure discrete spectrum gave us both the language in which to frame our questions and the means to test our arguments. We are grateful to all the researchers who have developed the theory, methods and examples on which we draw.

While studying the three-letter case, the second author, Chuyu Liu, examined the existing approaches and asked where their difficulties lay in the general case. She posed two questions: ``Can we use the geometry to find just one cycle with sufficiently strong cancellation?'' and ``Why not try a proof by contradiction?'' As the growth comparison for cycles took shape, the connection between the two questions became clear. A single nonzero cycle of slow growth suffices to bound the growth of every other cycle. Yet if a typical phase admitted more than one tiling history, it would give rise to a cycle growing too fast for that bound. This contradiction is a key step in the proof.

We used OpenAI's ChatGPT Pro to help us work through the proof.


\begin{thebibliography}{99}\raggedright
\bibitem{en:Adam}
B. Adamczewski. Balances for fixed points of primitive substitutions.
\emph{Theoret. Comput. Sci.} \textbf{307} (2003), 47--75.
\href{https://doi.org/10.1016/S0304-3975(03)00092-6}{\mbox{doi:10.1016/S0304-3975(03)00092-6}}.

\bibitem{en:Survey}
S. Akiyama, M. Barge, V. Berthé, J.-Y. Lee and A. Siegel.
On the Pisot substitution conjecture. In \emph{Mathematics of Aperiodic Order},
Progress in Mathematics \textbf{309}, Birkhäuser, 2015, 33--72.
\href{https://doi.org/10.1007/978-3-0348-0903-0_2}{\mbox{doi:10.1007/978-3-0348-0903-0\_2}}.

\bibitem{en:AL}
S. Akiyama and J.-Y. Lee. Algorithm for determining pure pointedness of self-affine tilings.
\emph{Adv. Math.} \textbf{226} (2011), 2855--2883.
\href{https://doi.org/10.1016/j.aim.2010.07.019}{\mbox{doi:10.1016/j.aim.2010.07.019}}.

\bibitem{en:AP}
J. E. Anderson and I. F. Putnam. Topological invariants for substitution tilings and their associated $C^*$-algebras.
\emph{Ergodic Theory Dynam. Systems} \textbf{18} (1998), 509--537.
\href{https://doi.org/10.1017/S0143385798100457}{\mbox{doi:10.1017/S0143385798100457}}.

\bibitem{en:AI}
P. Arnoux and S. Ito. Pisot substitutions and Rauzy fractals.
\emph{Bull. Belg. Math. Soc. Simon Stevin} \textbf{8} (2001), 181--207.
\href{https://doi.org/10.36045/bbms/1102714169}{\mbox{doi:10.36045/bbms/1102714169}}.

\bibitem{en:BBK}
V. Baker, M. Barge and J. Kwapisz. Geometric realization and coincidence for reducible non-unimodular Pisot tiling spaces with an application to $\beta$-shifts.
\emph{Ann. Inst. Fourier (Grenoble)} \textbf{56} (2006), 2213--2248.
\href{https://doi.org/10.5802/aif.2238}{\mbox{doi:10.5802/aif.2238}}.

\bibitem{en:Rank}
M. Barge. Factors of Pisot tiling spaces and the coincidence rank conjecture.
\emph{Bull. Soc. Math. France} \textbf{143} (2015), 357--381.
\href{https://doi.org/10.24033/bsmf.2691}{\mbox{doi:10.24033/bsmf.2691}}.

\bibitem{en:Barge}
M. Barge. The Pisot conjecture for $\beta$-substitutions.
\emph{Ergodic Theory Dynam. Systems} \textbf{38} (2018), 444--472.
\href{https://doi.org/10.1017/etds.2016.44}{\mbox{doi:10.1017/etds.2016.44}}.

\bibitem{en:BD}
M. Barge and B. Diamond. Coincidence for substitutions of Pisot type.
\emph{Bull. Soc. Math. France} \textbf{130} (2002), 619--626.
\href{https://doi.org/10.24033/bsmf.2433}{\mbox{doi:10.24033/bsmf.2433}}.

\bibitem{en:BKell}
M. Barge and J. Kellendonk. Proximality and pure point spectrum for tiling dynamical systems.
\emph{Michigan Math. J.} \textbf{62} (2013), 793--822.
\href{https://doi.org/10.1307/mmj/1387226166}{\mbox{doi:10.1307/mmj/1387226166}}.

\bibitem{en:BK}
M. Barge and J. Kwapisz. Geometric theory of unimodular Pisot substitutions.
\emph{Amer. J. Math.} \textbf{128} (2006), 1219--1282.
\href{https://doi.org/10.1353/ajm.2006.0037}{\mbox{doi:10.1353/ajm.2006.0037}}.

\bibitem{en:BSW}
M. Barge, S. Štimac and R. F. Williams. Pure discrete spectrum in substitution tiling spaces.
\emph{Discrete Contin. Dyn. Syst.} \textbf{33} (2013), 579--597.
\href{https://doi.org/10.3934/dcds.2013.33.579}{\mbox{doi:10.3934/dcds.2013.33.579}}.

\bibitem{en:BJS}
V. Berthé, T. Jolivet and A. Siegel. Substitutive Arnoux--Rauzy sequences have pure discrete spectrum.
\emph{Unif. Distrib. Theory} \textbf{7} (2012), 173--197.
\href{https://arxiv.org/abs/1108.5574}{arXiv:1108.5574}.

\bibitem{en:BS}
A. I. Bufetov and B. Solomyak. A spectral cocycle for substitution systems and translation flows.
\emph{J. Anal. Math.} \textbf{141} (2020), 165--205.
\href{https://doi.org/10.1007/s11854-020-0127-2}{\mbox{doi:10.1007/s11854-020-0127-2}}.

\bibitem{en:CanS}
V. Canterini and A. Siegel. Geometric representation of substitutions of Pisot type.
\emph{Trans. Amer. Math. Soc.} \textbf{353} (2001), 5121--5144.
\href{https://doi.org/10.1090/S0002-9947-01-02797-0}{\mbox{doi:10.1090/S0002-9947-01-02797-0}}.

\bibitem{en:CS}
A. Clark and L. Sadun. When size matters: subshifts and their related tiling spaces.
\emph{Ergodic Theory Dynam. Systems} \textbf{23} (2003), 1043--1057.
\href{https://doi.org/10.1017/S0143385702001633}{\mbox{doi:10.1017/S0143385702001633}}.

\bibitem{en:DT}
J.-M. Dumont and A. Thomas. Systèmes de numération et fonctions fractales relatifs aux substitutions.
\emph{Theoret. Comput. Sci.} \textbf{65} (1989), 153--169.
\href{https://doi.org/10.1016/0304-3975(89)90041-8}{\mbox{doi:10.1016/0304-3975(89)90041-8}}.

\bibitem{en:DP}
F. Durand and S. Petite. Conjugacy of unimodular Pisot substitution subshifts to domain exchanges.
\emph{Ann. H. Lebesgue} \textbf{6} (2023), 1259--1289.
\href{https://doi.org/10.5802/ahl.188}{\mbox{doi:10.5802/ahl.188}}.

\bibitem{en:Fox}
R. H. Fox. Free differential calculus. I. Derivation in the free group ring.
\emph{Ann. of Math. (2)} \textbf{57} (1953), 547--560.
\href{https://doi.org/10.2307/1969736}{\mbox{doi:10.2307/1969736}}.

\bibitem{en:GH}
W. H. Gottschalk and G. A. Hedlund. \emph{Topological Dynamics}.
American Mathematical Society Colloquium Publications \textbf{36}, American Mathematical Society, Providence, RI, 1955.
\href{https://doi.org/10.1090/coll/036}{\mbox{doi:10.1090/coll/036}}.

\bibitem{en:HS}
M. Hollander and B. Solomyak. Two-symbol Pisot substitutions have pure discrete spectrum.
\emph{Ergodic Theory Dynam. Systems} \textbf{23} (2003), 533--540.
\href{https://doi.org/10.1017/S0143385702001384}{\mbox{doi:10.1017/S0143385702001384}}.

\bibitem{en:MA}
P. Mercat and S. Akiyama. Yet another characterization of the Pisot substitution conjecture.
In \emph{Substitution and Tiling Dynamics: Introduction to Self-inducing Structures}, Lecture Notes in Mathematics \textbf{2273}, Springer, Cham, 2020, 397--448.
\href{https://doi.org/10.1007/978-3-030-57666-0_8}{\mbox{doi:10.1007/978-3-030-57666-0\_8}}.

\bibitem{en:MT}
M. Minervino and J. Thuswaldner. The geometry of non-unit Pisot substitutions.
\emph{Ann. Inst. Fourier (Grenoble)} \textbf{64} (2014), 1373--1417.
\href{https://doi.org/10.5802/aif.2884}{\mbox{doi:10.5802/aif.2884}}.

\bibitem{en:Nakaishi}
K. Nakaishi. Pisot substitution conjecture and Rauzy fractals.
\href{https://arxiv.org/abs/2401.07771v1}{arXiv:2401.07771v1}, 2024.

\bibitem{en:Rauzy}
G. Rauzy. Nombres algébriques et substitutions.
\emph{Bull. Soc. Math. France} \textbf{110} (1982), 147--178.
\href{https://doi.org/10.24033/bsmf.1957}{\mbox{doi:10.24033/bsmf.1957}}.

\bibitem{en:Sie}
A. Siegel. Représentation des systèmes dynamiques substitutifs non unimodulaires.
\emph{Ergodic Theory Dynam. Systems} \textbf{23} (2003), 1247--1273.
\href{https://doi.org/10.1017/S0143385702001232}{\mbox{doi:10.1017/S0143385702001232}}.

\bibitem{en:SS}
V. F. Sirvent and B. Solomyak. Pure discrete spectrum for one-dimensional substitution systems of Pisot type.
\emph{Canad. Math. Bull.} \textbf{45} (2002), 697--710.
\href{https://doi.org/10.4153/CMB-2002-062-3}{\mbox{doi:10.4153/CMB-2002-062-3}}.

\bibitem{en:Sol}
B. Solomyak. Dynamics of self-similar tilings.
\emph{Ergodic Theory Dynam. Systems} \textbf{17} (1997), 695--738.
\href{https://doi.org/10.1017/S0143385797084988}{\mbox{doi:10.1017/S0143385797084988}}. Correction: \emph{ibid.} \textbf{19} (1999), 1685. \href{https://doi.org/10.1017/S014338579917161X}{\mbox{doi:10.1017/S014338579917161X}}.
\end{thebibliography}
\end{document}